\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\CE}{CE}
\DeclareMathOperator{\og}{og}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\title{Hadamard critical exponents of bounded-degree graphs at large odd girth}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let \(F(D)\) be the limiting supremum of the Hadamard critical exponents
of graphs of maximum degree at most \(D\) as the required odd girth
tends to infinity. We prove that
\[
 2-F(D)=\frac{4\log 2}{\log D}
 +\frac{4\log 2\,\log\log D}{(\log D)^2}
 +O((\log D)^{-2}).
\]
For the upper bound on \(F(D)\), we average Schur complements on finite
trees of nonbacktracking walks and estimate the powered matrix after
subtracting a diagonal congruence of the original matrix. For the lower
bound, we construct weighted graphs of arbitrarily large ordinary girth
by iterated two-sheeted covers that preserve a lower spectral bound.
\end{abstract}


\section{Introduction}

For a finite simple graph \(G\), let \(\mathcal P(G)\) consist of the
entrywise nonnegative real symmetric positive semidefinite matrices
\(A\) indexed by \(V(G)\) with \(A_{ij}=0\) on distinct nonadjacent pairs.
For \(p>0\) put \(A^{\circ p}=(A_{ij}^p)\), with \(0^p=0\). The Hadamard
critical exponent is
\[
 \CE(G)=\inf\{a\ge0:A^{\circ p}\succeq0\text{ for every }p>a
                         \text{ and every }A\in\mathcal P(G)\}.
\]
Guillot, Khare and Rajaratnam \cite[Theorem~4.10]{GKR} proved that
\(\CE(G)=1\) for connected bipartite graphs on at least three vertices
(see also the corrigendum \cite{GKRcorr}).
Bouthat and Guillot \cite[Theorem~4.1]{BG} proved that the supremum
for connected triangle-free graphs is two. How close to two can the
exponent remain if every ball of a prescribed radius must be bipartite
and the maximum degree is fixed?

Write \(\og(G)\) for the length of a shortest odd cycle, taking
\(\og(G)=\infty\) for bipartite graphs. For \(D\ge1\) and integers
\(g\ge4\), define
\[
 F_g(D)=\sup\{\CE(G):\Delta(G)\le D,\ \og(G)\ge g\},
 \qquad F(D)=\lim_{g\to\infty}F_g(D),
\]
where \(\Delta\) denotes maximum degree. The limit exists since
\(F_g(D)\) is nonincreasing in \(g\) and lies in \([0,2]\) by
Section~\ref{trees}. All logarithms are natural.

\begin{theorem}\label{main}
Put \(L=\log D\) and \(B=4\log 2\). For all sufficiently large \(D\),
\begin{equation}\label{bounds}
 \frac{B}{L-\log L+40}\le 2-F(D)\le\frac{B}{L-\log L-10}.
\end{equation}
Consequently, as \(D\to\infty\),
\[
 2-F(D)=\frac{4\log 2}{\log D}
 +\frac{4\log 2\,\log\log D}{(\log D)^2}
 +O((\log D)^{-2}).
\]
\end{theorem}

The same bounds hold for \(F_g(D)\) whenever \(g>2\lceil L^2\rceil+1\).
The scale \(L-\log L\) arises in two ways. In the positivity argument
we subtract a multiple \(tw\) from the powered weight \(w^p\) on
selected edges. Taking \(Dt^2=1/L\) keeps the total contribution of
negative differences small. At \(2-p\sim B/L\), the maximum of
\((w^p-tw)/w^2\) occurs at \(w\) of order \(\sqrt{L/D}\).
Our examples realize this scale with about \(D/L\) edges of this
weight at each vertex. The remaining edges have smaller weight but the same
total weight at each vertex. The challenge is to raise the girth while
keeping the input matrix positive definite. We do so by prescribing
signs on disjoint cycles and controlling the remaining edges by a
weighted signing theorem.

\section{Schur complements on finite trees}\label{trees}

We recall the triangle-free estimate of \cite[Lemma~4.4]{BG}.
For \(A\in\mathcal P(G)\), a zero diagonal entry forces a zero row
and column by the two-by-two principal minors. Delete these indices.
With \(P=\operatorname{diag}(A_{ii}^{-1/2})\) we have
\[
 PAP=I+W,\qquad (PAP)^{\circ p}=P^pA^{\circ p}P^p,
\]
where \(W\) has zero diagonal and \(0\le w_{ij}\le1\).
Thus take \(A=I+W\) and replace \(G\) by the graph of positive
off-diagonal entries, which inherits both graph bounds.
In a triangle-free graph the neighbors of \(i\) are independent.
The Schur complement of their identity block gives
\(\sum_{j\sim i}w_{ij}^2\le1\). Hence for \(p\ge2\) the powered
matrix is diagonally dominant and positive semidefinite by
\(2|z_i z_j|\le z_i^2+z_j^2\).

For smaller powers we can assume \(I+W\) positive definite by replacing
\(W\) by \((1-\rho)W\), \(0<\rho<1\), and passing to the limit
\(\rho\downarrow0\) in each powered quadratic form.

\begin{lemma}\label{tree}
Suppose \(I+W\) is positive definite and \(\og(G)>2H+1\) for an
integer \(H\ge2\). There are positive numbers \(r_{ij},u_{ij}\)
on oriented edges such that, writing
\[
 s_i=\sum_{j\sim i}r_{ij},\quad m_i=\max_{j\sim i}r_{ij}
 \quad(\max\varnothing=0),\qquad a_{ij}=r_{ij}u_{ij},
\]
we have \(s_i<1\) and
\begin{align}
 1-s_i+r_{ij}&\le u_{ij}\le\min\{1,1-s_i+r_{ij}+H^{-1}\},\label{u}\\
 w_{ij}^2&\le r_{ji}u_{ij}\le r_{ji},\qquad
 w_{ij}^2\le\sqrt{a_{ij}a_{ji}}.\label{w}
\end{align}
If \(m_i>1/2\) and \(r_{ij}<m_i\), then \(u_{ij}\le3\sqrt{1-m_i}\).
\end{lemma}

\begin{proof}
Distance parity gives a bipartition of each induced radius-\(H\) ball.
An edge within one class would give an odd closed walk of length
at most \(2H+1\), hence an odd cycle of at most that length by
splitting at repeated vertices. Changing signs on one class gives
\(I-W_{\mathrm{ball}}\) positive definite.

Root a tree at \(i\) whose vertices are walks from \(i\) of length
at most \(H\) without immediate reversals. Join each walk to its
one-step extensions with the original edge weights. Tree edges
above a given edge form a matching between the two endpoint fibers,
since the step back to a parent is excluded from the extensions.
For a tree vector \(z\), let \(y_v\) be the Euclidean norm of its
entries over walks ending at \(v\). Cauchy--Schwarz on the matchings gives
\[
 z^\top W_{\mathrm{tree}}z\le y^\top W_{\mathrm{ball}}y,\qquad
 \|z\|_2=\|y\|_2.
\]
Thus \(I-W_{\mathrm{tree}}\) is positive definite at every root and depth
up to \(H\).

In \(I-W_{\mathrm{tree}}\), eliminating a leaf with diagonal entry \(b\)
subtracts \(w^2/b\) from its
parent's diagonal, where \(w\) is the edge weight, and changes no other remaining entry. Thus at
depth \(h+1\) the branch through \(j\) reduces the root pivot at
\(i\) by
\[
 r_{ij}^{(h+1)}=\frac{w_{ij}^2}{1-\sum_{k\sim j,\,k\ne i}r_{jk}^{(h)}},
 \qquad r_{ij}^{(0)}=0,\quad 0\le h<H.
\]
All pivots are positive, including \(1-\sum_j r_{ij}^{(h)}\)
for \(h\le H\). Put \(r_{ij}=H^{-1}\sum_{h=1}^H r_{ij}^{(h)}\),
so \(s_i<1\). The denominators for the reverse orientation have mean
\[
 v_{ij}=\frac1H\sum_{h=0}^{H-1}
 \left(1-\sum_{k\sim i,\,k\ne j}r_{ik}^{(h)}\right)
 =1-s_i+r_{ij}+\frac1H\sum_{k\sim i,\,k\ne j}r_{ik}^{(H)}.
\]
Since the last sum is less than one and each denominator is at most
one, \(v_{ij}\) satisfies \eqref{u}. Each denominator times
\(r_{ji}^{(h+1)}\) equals \(w_{ij}^2\), so Cauchy--Schwarz on
their square roots gives \(w_{ij}^2\le r_{ji}v_{ij}\).

Set \(u_{ij}=v_{ij}\) unless \(r_{i\ell}=m_i>1/2\) and \(j\ne\ell\).
In this case put \(\delta=1-m_i\). For \(1\le h<H\) the denominator
for \(r_{ji}^{(h+1)}\) is at most
\[
 1-r_{i\ell}^{(h)}\le\sum_{n=1}^H(1-r_{i\ell}^{(n)})=H\delta.
\]
Hence \(r_{ji}\ge (H-1)w_{ij}^2/(H^2\delta)\), so we can take
\(u_{ij}=\min\{v_{ij},2H\delta\}\). Since \(1-s_i+r_{ij}\le\delta\),
\eqref{u} persists and
\[
 u_{ij}\le\delta+\min\{H^{-1},2H\delta\}
 \le\delta+\sqrt{2\delta}\le3\sqrt\delta.
\]
Multiplying \(w_{ij}^2\le r_{ji}u_{ij}\) for the two orientations
gives the geometric mean bound in \eqref{w}.
\end{proof}

\section{An upper bound on the critical exponent}

\begin{proposition}\label{upper}
For all sufficiently large \(D\), if \(\Delta(G)\le D\) and
\(\og(G)>2\lceil L^2\rceil+1\), then
\(\CE(G)\le 2-B/(L-\log L+40)\).
\end{proposition}

Use the normalization of Section~\ref{trees}. Put
\[
\begin{gathered}
 H=\lceil L^2\rceil,\quad \eta=\frac B{L-\log L+40},\quad
 p_0=2-\eta,\quad q=p_0/2,\\
 t=(DL)^{-1/2},\qquad c=4-40/L,\qquad \eps=L^{-1/2}.
\end{gathered}
\]
We take \(D\) large enough that \(q\ge0.9\) and \(3\le c<4\).
Then \(D^{1-q}\to4\) and \(L^{1-q}\to1\). All error bounds are
uniform over the graphs and matrices.

\begin{lemma}\label{scalar}
For \(p_0\le p\le2\) and \(0\le w\le1\) we have
\(-t^2\le w^p-tw\le cw^2\).
\end{lemma}

\begin{proof}
Use \(w^p-tw\ge w^2-tw\ge-t^2/4\). For the upper bound take
\(p=p_0\) and \(w>0\). Differentiation gives
\[
 \max_{w>0}(w^{-\eta}-t/w)=(1-\eta)(\eta/t)^{\eta/(1-\eta)}=:C,
 \qquad w^{1-\eta}=t/\eta
\]
at the maximum. Substituting
\(\eta=B/L+B(\log L-40)/L^2+O((\log L)^2/L^3)\) gives
\begin{align*}
 \log C&=\log(1-\eta)+\frac{\eta}{1-\eta}
       \left(\log\eta+\frac{L+\log L}{2}\right)\\
 &=\log4+\frac{B(\log B-21)+B^2/2}{L}
    +O\left(\frac{(\log L)^2}{L^2}\right).
\end{align*}
The coefficient of \(1/L\) is less than \(-10\), while
\(\log c=\log4-10/L+O(L^{-2})\). Thus \(C\le c\).
\end{proof}

Apply Lemma~\ref{tree} and fix \(p\in[p_0,2]\). When \(m_i\) is small, \eqref{u} gives
\(\sum_j a_{ij}=s_i(1-s_i)+O(m_i+H^{-1})\).
The main term is largest at \(s_i=1/2\), where the factor
\(D^{1-q}\) from concavity would leave little room in a row estimate.
Call \(i\) \emph{active} if
\[
 1/4\le s_i\le3/4,\qquad m_i\le1/100.
\]
Let \(T\) be diagonal with \(T_{ii}=\sqrt t\) at active vertices
and zero elsewhere. We seek \(b_{ij}\ge0\) satisfying
\begin{equation}\label{cert}
 \sum_j b_{ij}\le1-T_{ii}^2,\qquad
 |w_{ij}^p-T_{ii}T_{jj}w_{ij}|\le\sqrt{b_{ij}b_{ji}}.
\end{equation}
These imply \(A^{\circ p}-TAT\succeq0\), since the absolute value
of each edge cross term is at most \(b_{ij}z_i^2+b_{ji}z_j^2\).

Put \(M=1-10^{-6}\). On edges oriented out of \(i\), set
\begin{equation}\label{alloc}
 b_{ij}=
 \begin{cases}
 t^2+ca_{ij},&i\text{ active},\ r_{ij}\le1/L,\\
 t^2+2a_{ij},&i\text{ active},\ r_{ij}>1/L,\\
 m_i^q,&i\text{ inactive},\ r_{ij}=m_i>M,\\
 (1+\eps)a_{ij}^q,&\text{otherwise}.
 \end{cases}
\end{equation}
The term \(t^2\) covers negative differences in Lemma~\ref{scalar}.
The smaller coefficient in the second case offsets the larger squares
\(r_{ij}^2\) in the row sum. Call the third case exceptional. It occurs at most once per
vertex since \(s_i<1\). At every inactive vertex \(b_{ij}\ge a_{ij}^q\).

\begin{lemma}\label{row}
The row inequality in \eqref{cert} holds.
\end{lemma}

\begin{proof}
Suppress \(i\) and write \(x=\sum_{r_j>1/L}r_j\), \(y=s-x\).
At an active vertex \(a_j\ge r_j/4\) and
\[
 \sum_j a_j\le s(1-s)+H^{-1}+\sum_j r_j^2
 \le 1/4+H^{-1}+1/L+x/100
\]
by \eqref{u}. Since \(Dt^2=1/L\),
\begin{align*}
 \sum_j b_j
 &\le 1/L+c(1/4+H^{-1}+1/L+x/100)-(c-2)x/4\\
 &\le1-5/L+4/L^2\le1-t,
\end{align*}
using the negative coefficient of \(x\) and \(t=o(1/L)\).

If \(m>M\), put \(\delta=1-m\). The other coordinates sum to
at most \(\delta\) and have \(u_j\le3\sqrt\delta\) by Lemma~\ref{tree}.
By concavity, \(\sum_j z_j^q\le D^{1-q}(\sum_j z_j)^q\) for at most
\(D\) nonnegative numbers. Thus
\[
 \sum_j b_j\le(1-\delta)^q+(1+\eps)3^qD^{1-q}\delta^{3q/2}
 \le1-q\delta+30\delta^{1.35}\le1,
\]
as \(D^{1-q}\le5\) eventually and \(30(10^{-6})^{0.35}<0.9\).

Finally suppose \(i\) is inactive and \(m\le M\).
For \(r_j>1/L\) use \(r_j^q\le L^{1-q}r_j\) and
\(r_j\le\min\{x,M\}\). By \eqref{u} and concavity,
\begin{align*}
 \sum_{r_j>1/L}a_j^q&\le L^{1-q}x(1-s+\min\{x,M\}+H^{-1})^q,\\
 \sum_{r_j\le1/L}a_j^q&\le D^{1-q}[y(1-s+1/L+H^{-1})]^q.
\end{align*}
Since \(z^q\to z\) uniformly on \([0,3]\) by joint continuity,
\(\sum_j b_j\le f(x,y)+o(1)\), where
\[
 f(x,y)=x(1-x-y+\min\{x,M\})+4y(1-x-y)
 \le4y(1-y)+(1-5y)x.
\]
On \(x,y\ge0,\ x+y\le1\), the last expression for \(y<1/5\)
is maximized at \(x=1-y\), giving \((1-y)^2\). At the only
possible equality with one, \(f(1,0)=M<1\). For \(y\ge1/5\)
the bound is at most \(4y(1-y)\le1\), with equality to one only
at \((0,1/2)\). Inactivity and \(1/L<1/100\) imply
\[
 x+y\le1/4\quad\text{or}\quad x+y\ge3/4\quad\text{or}\quad x\ge1/100.
\]
This compact subset of the triangle excludes \((0,1/2)\), so
\(\max f<1\) there. The uniform error is eventually smaller than
this fixed gap.
\end{proof}

\begin{lemma}\label{edge}
The edge inequality in \eqref{cert} holds.
\end{lemma}

\begin{proof}
First, at an active vertex
\begin{equation}\label{compare}
 (1+\eps)b_{ij}\ge a_{ij}^q.
\end{equation}
Indeed, if \(r_{ij}>1/L\) then \(a_{ij}\ge1/(4L)\) and
\(a_{ij}^{q-1}\le(4L)^{1-q}<2\). For \(r_{ij}\le1/L\) and
\(a_{ij}\ge1/(DL^2)\),
\[
 a_{ij}^{q-1}\le(DL^2)^{1-q}
 =4(1+O((\log L)/L))\le(1+\eps)c
\]
since \((\log L)/L=o(\eps)\). Below this cutoff,
\(a_{ij}^q\le(DL^2)^{1-q}/(DL^2)\le t^2\).

If \(j\) is inactive then \(T_{jj}=0\) and
\(w_{ij}^p\le w_{ij}^{2q}\le(a_{ij}a_{ji})^{q/2}\) by \eqref{w}.
This suffices if \(i\) is inactive. If \(i\) is active and \(ji\)
is nonexceptional, the factor \(1+\eps\) in \(b_{ji}\) compensates
for that in \eqref{compare}. If \(i\) is active and \(ji\) exceptional,
use \(w_{ij}^2\le r_{ij}\) to get
\[
 w_{ij}^{2p}\le r_{ij}^{2q}\le(1/100)^{2q-1}r_{ij}
 \le r_{ij}m_j^q/2\le b_{ij}b_{ji},
\]
since \(q\ge0.9\), \(m_j>M\) and \(b_{ij}\ge2a_{ij}\ge r_{ij}/2\).

For two active endpoints, Lemma~\ref{scalar} bounds any negative
difference in absolute value by \(t^2\), covered at both ends.
If \(r_{ij},r_{ji}\le1/L\), it also gives
\[
 w_{ij}^p-tw_{ij}\le cw_{ij}^2\le c\sqrt{a_{ij}a_{ji}}
 \le\sqrt{b_{ij}b_{ji}}.
\]
Otherwise assume \(r_{ij}>1/L\). Using both bounds in \eqref{w},
\begin{align*}
 w_{ij}^p&\le(w_{ij}^2)^{2q-1}(w_{ij}^2)^{1-q}
 \le\sqrt{a_{ij}a_{ji}}
       \left(\frac{r_{ji}}{a_{ij}a_{ji}}\right)^{1-q}\\
 &\le\sqrt{a_{ij}a_{ji}}\,(16L)^{1-q}\le2\sqrt{a_{ij}a_{ji}}.
\end{align*}
Here \(a_{ij}\ge r_{ij}/4\), \(a_{ji}\ge r_{ji}/4\) and
\((16L)^{1-q}\to1\). Both coefficients in \eqref{alloc} at active
vertices are at least two.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{upper}]
Lemmas~\ref{row} and~\ref{edge} give \(A^{\circ p}\succeq TAT\succeq0\)
for \(p_0\le p\le2\). Section~\ref{trees} handles the limiting
argument and all \(p\ge2\).
\end{proof}

\section{Weighted signings}

We give the argument of Marcus, Spielman and Srivastava \cite{MSS}
in the form needed for the new eigenvalues of a two-sheeted cover.

\begin{lemma}\label{sign}
Let \(K\) be a finite loopless multigraph with edge weights \(h_f>0\)
and \(\sum_{f\ni v}h_f^2\le S^2\) at each vertex, where \(S\ge0\)
and parallel edges count separately. There are signs \(\xi_f=\pm1\)
such that \(U_{uv}=\sum_{f=uv}\xi_f h_f\) defines a matrix
\(U\succeq-2SI\).
\end{lemma}

\begin{proof}
The edgeless case is immediate. Otherwise \(S>0\). We first bound the
largest root of the expected characteristic polynomial for independent
fair signs. Permutation expansion gives
\[
 \E\det(zI-U)=\mu_K(z):=\sum_M(-1)^{|M|}z^{|V(K)|-2|M|}
                              \prod_{f\in M}h_f^2,
\]
summing over matchings including the empty matching. A permutation
cycle of length at least three uses a centered entry just once,
independently of the other unordered pairs. A transposition contributes
\(-\E U_{uv}^2=-\sum_{f=uv}h_f^2\), since distinct parallel edges
have independent signs. Disjoint transpositions are independent.

Fix \(z>2S\). We prove simultaneously for every induced subgraph
\(R\) that \(\mu_R(z)>0\) and that \(\mu_R(z)/\mu_{R-v}(z)>S\)
for each \(v\in V(R)\). Start with \(\mu_\varnothing=1\).
Partition matchings according to whether \(v\) is uncovered or
covered by a particular edge \(f=vu\). Suppressing the argument \(z\),
we obtain
\begin{equation}\label{ratio}
 \frac{\mu_R}{\mu_{R-v}}
 =z-\sum_{f=vu\in E(R)}h_f^2\frac{\mu_{R-v-u}}{\mu_{R-v}}
 \ge z-\frac1S\sum_{f\ni v}h_f^2\ge z-S>S.
\end{equation}
Indeed, induction applied at \(u\) in \(R-v\) bounds each fraction
in the sum by \(1/S\), and \(\mu_{R-v}>0\) gives positivity of
\(\mu_R\). Thus \(\mu_K\) has no real root above \(2S\).

We next prove real-rootedness of the expectation for independent
signs with arbitrary probabilities, including deterministic signs.
For \(f=uv\) put \(v_f=\sqrt{h_f}(\mathbf e_u+\xi_f\mathbf e_v)\)
in the coordinate basis, \(X_f=v_fv_f^\top\), and \(Q_f=\E X_f\).
With \(J\) diagonal, \(J_{uu}=\sum_{f\ni u}h_f\), we have
\(U=\sum_f X_f-J\) and
\[
 \E\det(zI-U)=
 \left.\prod_f(1-\partial_{y_f})
 \det\left(zI+J+\sum_f y_fQ_f\right)\right|_{y=0}.
\]
With \(X_f\) in place of \(Q_f\), rank one makes the determinant
affine in each \(y_f\), so the operators substitute \(y_f=-1\).
By column expansion, square-free coefficients are multilinear in
the corresponding matrices. By independence their expectations are
obtained by replacing each \(X_f\) by \(Q_f\). Monomials with repeated
variables vanish after the indicated differentiations and evaluation.

When all variables have positive imaginary part, the matrix inside
the determinant has positive definite imaginary part since
\(Q_f\succeq0\), hence is nonsingular. Each \(1-\partial_y\)
preserves this nonvanishing. Fix the other variables in the upper
half-plane and call the polynomial \(P(y)\). If nonconstant,
\(P'/P=\sum_\lambda 1/(y-\lambda)\) over its roots with multiplicity
has strictly negative imaginary part there since
\(\operatorname{Im}\lambda\le0\). Thus \(P'/P\ne1\), also true for
constant \(P\). After all operations set \(y_f=\mathrm i\tau\) and
let \(\tau\downarrow0\). By continuity of the roots of monic
polynomials of fixed degree, the limit in \(z\) has no root in the
open upper half-plane. Its coefficients are real, so all roots are real.

Starting with fair signs, fix one sign at a time. Let \(P_+,P_-\)
be the two resulting conditional expectations with later signs fair.
Every \(P_\theta=\theta P_++(1-\theta)P_-\), \(0\le\theta\le1\),
is real-rooted by giving the next sign probability \(\theta\) of being
positive. Write \(r(\theta)\) for the largest root. If
\(r(1/2)<\min\{r(0),r(1)\}\), any number strictly between these
bounds would, by continuity, be a root at two parameters on opposite
sides of \(1/2\). Affine dependence would make it a root
at \(1/2\), a contradiction. We can therefore keep the largest root
nonincreasing. By \eqref{ratio} the resulting signing has largest
eigenvalue at most \(2S\). Negating all signs proves the lemma.
\end{proof}

\section{Increasing girth by two-sheeted covers}

We adapt Linial's construction, recorded by Csikv\'ari
\cite[Lemma~4.4]{Csikvari}. A loop has two incidences, contributes
twice its weight to the adjacency diagonal and counts as a cycle
of length one. Distinct parallel nonloop edges form a cycle of
length two. Longer cycles are simple. Girth is the minimum cycle
length, infinite for forests. A cover is a surjective weight-preserving
graph map inducing a bijection on incidences at each vertex.

\begin{lemma}\label{cover}
Let \(K\) be a finite multigraph with weights in \((0,h]\) and
sum of squared weights over incidences at each vertex at most \(S^2\),
where \(S,h\ge0\). If its adjacency matrix satisfies
\(W_K\succeq-(2S+2h)I\), then for every integer \(g\ge3\) it has
a finite cover of girth at least \(g\) satisfying the same bound.
\end{lemma}

\begin{proof}
Orient each edge \(f=uv\) once and choose a sign \(\xi_f\).
For each \(\alpha=\pm1\), join \((u,\alpha)\) to \((v,\xi_f\alpha)\)
with the original weight. A positive loop gives two loops and a
negative loop gives two parallel edges. Forgetting the sheet gives
a cover, preserving both local weight bounds.

Write \(U\) for the signed adjacency, counting each loop twice.
On the two orthogonal subspaces of functions
\(x(v,\alpha)=z_v\) and \(x(v,\alpha)=\alpha z_v\), summing over
incidences gives respectively \((W_Kz)_v\) and \(\alpha(Uz)_v\).
Thus the lifted adjacency is orthogonally similar to \(W_K\oplus U\).

We may prescribe arbitrary signs on vertex-disjoint cycles. Their
signed adjacency has absolute row sums at most \(2h\), hence is bounded
below by \(-2hI\). Give all other loops positive signs, contributing
a positive semidefinite diagonal. The remaining nonloop edges satisfy
Lemma~\ref{sign} with the same \(S\). Choosing their signs accordingly
gives \(U\succeq-(2S+2h)I\). The direct sum now gives the same
bound on the lift, with no loss under iteration.

Fix a stage with current graph \(K_0\) of girth at least \(\ell\).
A cycle in any cover projects to a closed walk with no immediate
reversal, even at the closing point, by the incidence bijections.
In its vertex list including the final return, choose equal vertices
of minimum positive index separation. Separation one gives a loop,
two gives distinct parallel edges since reversals are excluded, and
larger separation
gives a simple cycle. Thus no shorter cycle than \(\ell\) can appear,
and a cycle of length \(\ell\) must project once around a cycle of
that length.

List the length-\(\ell\) cycles of this fixed \(K_0\). Process them
successively, retaining the composite cover onto \(K_0\). For the
next cycle \(C\), the inverse image of its vertices and cycle edges
is two-regular, hence a disjoint union of cycles. Its length-\(\ell\)
components are exactly the cycles projecting once around \(C\).
If there are any, give one edge of each such component sign \(-1\) and all
its other edges sign \(+1\). Extend these prescriptions and take the lift
as above. One traversal changes sheets, so none of these components lifts to a cycle of
length \(\ell\). This removal is permanent, since any later cycle
of that length would project to one at every intermediate stage.
After the finite list the girth is at least \(\ell+1\).
Iterating for \(\ell=1,\ldots,g-1\) proves the lemma.
\end{proof}

\section{Examples of arbitrarily large girth}

\begin{proposition}\label{lower}
For all sufficiently large \(D\) and every integer \(g\ge3\) there
is a finite simple graph \(G\) of girth at least \(g\) with
\(\Delta(G)\le D\) and \(\CE(G)\ge2-B/(L-\log L-10)\).
\end{proposition}

\begin{proof}
We adapt the two-layer construction of Bouthat and Guillot
\cite[Proposition~4.3]{BG} by taking the layers to be fibers over two vertices.
Fix \(D\) and put
\[
 \begin{gathered}
 k=\lfloor D/L\rfloor,\quad d=2\lfloor(D-k)/2\rfloor,\quad R=k/d,\\
 a=\frac{1-1/L}{2\sqrt{k(1+R)}},\quad b=Ra.
 \end{gathered}
\]
Join the vertices by \(k\) edges of weight \(a\) and put \(d/2\)
loops of weight \(b\) at each. Since \(db=ka\), the base adjacency
has all four entries equal to \(ka\) and is positive semidefinite.
At either vertex the incidence square sum is
\[
 S^2=ka^2+db^2=k(1+R)a^2.
\]
For large \(D\), \(0<R<1\) and
\(2S+2a=1-1/L+2a<1\) since \(a=O(\sqrt{L/D})\).

Apply Lemma~\ref{cover} with \(h=a\). The cover \(G\) is simple
because its girth is at least \(g\ge3\). Its adjacency \(W\) gives
\[
 A=I+W\succeq(1-2S-2a)I\succ0.
\]
Each vertex has \(d\) distinct neighbors in its own fiber and \(k\)
in the other, so \(\Delta(G)=d+k\le D\) and \(A\in\mathcal P(G)\).
Simplicity ensures that powering an off-diagonal entry powers a
single edge weight. Thus for the vector \(z\) equal to \(1\) on
one fiber and \(-1\) on the other,
\begin{equation}\label{eigen}
 (A^{\circ p}z)_v=(1+db^p-ka^p)z_v.
\end{equation}

Set \(\eta_*=B/(L-\log L-10)\) and \(p=2-\eta_*>1\).
As \(db^p=ka^pR^{p-1}<ka^p\), we have
\begin{align*}
 \log(ka^p-db^p)
 &=\frac{\eta_*}{2}\log k-p\log2+p\log(1-1/L)\\
 &\quad-\frac p2\log(1+R)+\log(1-R^{p-1}).
\end{align*}
Rounding gives \(\log k=L-\log L+O(L/D)\) and
\(R=1/L+O(L^{-2})\). Thus \(R^{p-1}=R\exp(-\eta_*\log R)
=(1+o(1))/L\). The first two terms satisfy
\begin{align*}
 \frac{\eta_*}{2}\log k&=\frac B2+\frac{5B}{L}+o(L^{-1}),\\
 -p\log2&=-2\log2+\frac{B\log2}{L}+o(L^{-1}).
\end{align*}
The remaining terms contribute respectively \(-2/L,-1/L,-1/L\)
up to \(o(L^{-1})\). Since \(B/2=2\log2\),
\[
 \log(ka^p-db^p)=\frac{5B+B\log2-4+o(1)}{L}>0.
\]
Hence the eigenvalue in \eqref{eigen} is strictly negative. Failure
at this \(p\) rules out every threshold below \(p\) in the definition
of \(\CE(G)\), independently of the prescribed girth.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Fix \(D\) sufficiently large. Since ordinary girth at least \(g\)
implies odd girth at least \(g\), Propositions~\ref{upper}
and~\ref{lower} give
\[
 2-\frac B{L-\log L-10}\le F_g(D)\le2-\frac B{L-\log L+40}
 \qquad(g>2\lceil L^2\rceil+1).
\]
Passing to the limit in \(g\) proves \eqref{bounds}.
For \(C=40\) and \(C=-10\) we have
\[
 \frac B{L-\log L+C}=\frac B L+\frac{B\log L}{L^2}
 -\frac{BC}{L^2}+O\left(\frac{(\log L)^2}{L^3}\right),
\]
which yields the stated expansion.
\end{proof}

\section{Further questions}

Does \(B/(2-F(D))-L+\log L\) converge as \(D\to\infty\)?
By \eqref{bounds} it lies in \([-10,40]\) for large \(D\).
Its limit would determine the constant term at order \(L^{-2}\).
The same estimates hold with ordinary girth in place of odd girth.
Do these two girth conditions give the same limiting supremum for
each fixed degree bound?


\bibliographystyle{abbrv}
\bibliography{refs}
\end{document}